\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Hoare Logic for Imp/While Programs in Lean~4: Soundness, Weakest Liberal Preconditions, Cook-Style Relative Completeness, and Total Correctness}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{HoareWhile.lean}, namespace \texttt{HoareWhile}, 1{,}601 lines, 65{,}602 bytes) of Hoare logic for the classic imperative Imp/While language. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~states, variable updates, arithmetic and Boolean expressions over $\mathbb{N}$ with syntactic substitution lemmas, and While commands; (ii)~big-step operational semantics with inversion principles, determinism, a direct semantic loop-invariant principle, bounded loop-iteration equivalence (\texttt{LoopIter}), semantic program equivalence laws, and unmodified-variable framing; (iii)~the partial-correctness Hoare proof system (\texttt{Skip}, \texttt{Assign}, \texttt{Seq}, \texttt{If}, \texttt{While}, and \texttt{Consequence}), derived rules, full soundness, consistency, and semantic structural rules including constancy/framing; (iv)~weakest liberal preconditions (\texttt{wlp}) with universal and structural characterizations, a greatest fixed-point theorem (\texttt{wlp\_while\_gfp}), conjunctivity, and countable bounded-iteration approximation (\texttt{wlpIter}); (v)~both unrestricted semantic completeness and Cook's (1978) relative completeness theorem (\texttt{cook\_relative\_completeness}) parameterized by an assertion fragment~$L$ that is expressive for \texttt{wlp} and closed under guard conjunction, where every assertion occurring in any \texttt{HoareIn L} derivation provably belongs to~$L$; (vi)~total correctness (\texttt{ValidTotal}, \texttt{HoareTotal}) with $\mathbb{N}$-valued loop variants, soundness, completeness via weakest preconditions (\texttt{wp}), and strict separation from partial correctness via the diverging loop \texttt{while true do skip}; and (vii)~concrete verified programs including temporary-variable swap, overflow-free arithmetic swap, countdown, Gauss summation, repeated-addition multiplication, factorial, and Euclidean division/remainder, together with explicit terminating execution witnesses. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard axioms (14 using no axioms at all, 7 using \texttt{propext}, and 9 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Hoare logic \cite{hoare1969} provides the canonical axiomatic framework for deductive verification of imperative programs. Over a minimal deterministic language of assignments, conditionals, sequential composition, and \texttt{while} loops, partial-correctness triples $\{P\}\,c\,\{Q\}$ express that whenever execution starts in a state satisfying~$P$ and terminates, the final state satisfies~$Q$. Establishing that this proof system is both \emph{sound} and (relatively) \emph{complete} rests on two foundational ideas: Dijkstra's weakest liberal preconditions \cite{dijkstra1975} and Cook's expressiveness theorem \cite{cook1978}, which shows that completeness holds relative to the assertion language's ability to express \texttt{wlp} and loop invariants (see also \cite{apt1981,winskel1993}).

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{HoareWhile.lean}, namespace \texttt{HoareWhile}). Every definition, operational lemma, metatheorem, and program verification is checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}, no \texttt{native\_decide}, and no custom axioms. Notably, the core partial-correctness metatheory---including \texttt{bigStep\_det}, \texttt{hoare\_sound}, \texttt{hoare\_consistent}, \texttt{wlp\_while\_gfp}, \texttt{hoare\_wlp}, \texttt{hoare\_complete}, and \texttt{cook\_relative\_completeness}---is completely constructive and depends on \emph{no axioms at all}. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded in \texttt{anc/verification.log}.

\section{Syntax, Expressions, and Big-Step Semantics}
\label{sec:syntax}

Program variables are indexed by $\mathrm{Var} := \mathbb{N}$ and states are total functions $\mathrm{State} := \mathrm{Var} \to \mathbb{N}$. State update $\mathrm{update}\,s\,x\,v$ maps $x \mapsto v$ and agrees with~$s$ elsewhere. We prove the standard algebraic update identities: \texttt{update\_eq}, \texttt{update\_ne}, \texttt{update\_shadow}, \texttt{update\_self}, and \texttt{update\_comm} (for distinct variables $x \ne y$).

\begin{definition}[Expressions and Commands]
Arithmetic expressions (\texttt{AExp}) are generated by constants \texttt{const n}, variables \texttt{var x}, addition \texttt{add}, truncated natural subtraction \texttt{sub}, and multiplication \texttt{mul}, evaluated by $\mathrm{evalA} : \mathrm{State} \to \mathrm{AExp} \to \mathbb{N}$. Boolean expressions (\texttt{BExp}) comprise \texttt{btrue}, \texttt{bfalse}, equality \texttt{beq}, order \texttt{ble}, negation \texttt{bnot}, conjunction \texttt{band}, and disjunction \texttt{bor}, evaluated by $\mathrm{evalB} : \mathrm{State} \to \mathrm{BExp} \to \mathbb{B}$. Commands (\texttt{Com}) are generated by:
\[
c ::= \mathrm{skip} \mid x := a \mid c_1 ; c_2 \mid \mathrm{if}\ b\ \mathrm{then}\ c_1\ \mathrm{else}\ c_2 \mid \mathrm{while}\ b\ \mathrm{do}\ c.
\]
\end{definition}

We define syntactic substitution \texttt{substA} and \texttt{substB} and verify exact agreement with state update:
\[
\mathrm{evalA}\,s\,(\mathrm{substA}\,x\,a\,e) = \mathrm{evalA}\,(\mathrm{update}\,s\,x\,(\mathrm{evalA}\,s\,a))\,e \qquad (\text{\normalfont\texttt{evalA\_substA}}),
\]
\[
\mathrm{evalB}\,s\,(\mathrm{substB}\,x\,a\,b) = \mathrm{evalB}\,(\mathrm{update}\,s\,x\,(\mathrm{evalA}\,s\,a))\,b \qquad (\text{\normalfont\texttt{evalB\_substB}}).
\]
Helper equivalences (\texttt{evalB\_beq\_true\_iff}, \texttt{evalB\_ble\_true\_iff}, \texttt{evalB\_ble\_false\_iff}, \texttt{evalB\_bnot\_true\_iff}, \texttt{evalB\_bnot\_false\_iff}) link Boolean guard evaluation directly to arithmetic propositions.

\begin{definition}[Big-Step Operational Semantics]
The inductive relation $\mathrm{BigStep}\,c\,s\,s'$ (written $\langle c, s \rangle \Downarrow s'$) is generated by the seven standard natural-semantics rules:
\begin{itemize}
\item $\langle \mathrm{skip}, s \rangle \Downarrow s$ and $\langle x := a, s \rangle \Downarrow \mathrm{update}\,s\,x\,(\mathrm{evalA}\,s\,a)$;
\item if $\langle c_1, s \rangle \Downarrow s'$ and $\langle c_2, s' \rangle \Downarrow s''$, then $\langle c_1; c_2, s \rangle \Downarrow s''$;
\item if $\mathrm{evalB}\,s\,b = \mathrm{true}$ and $\langle c_1, s \rangle \Downarrow s'$, then $\langle \mathrm{if}\ b\ \mathrm{then}\ c_1\ \mathrm{else}\ c_2, s \rangle \Downarrow s'$, and symmetrically for $\mathrm{false}$ and $c_2$;
\item if $\mathrm{evalB}\,s\,b = \mathrm{false}$, then $\langle \mathrm{while}\ b\ \mathrm{do}\ c, s \rangle \Downarrow s$;
\item if $\mathrm{evalB}\,s\,b = \mathrm{true}$, $\langle c, s \rangle \Downarrow s'$, and $\langle \mathrm{while}\ b\ \mathrm{do}\ c, s' \rangle \Downarrow s''$, then $\langle \mathrm{while}\ b\ \mathrm{do}\ c, s \rangle \Downarrow s''$.
\end{itemize}
\end{definition}

We prove exact bi-implication inversion lemmas for all five command constructors (\texttt{bigStep\_skip\_iff} through \texttt{bigStep\_while\_iff}), together with the following core operational properties:

\begin{theorem}[Operational Metatheory]
\begin{enumerate}
\item \emph{Determinism} (\texttt{bigStep\_det}): If $\langle c, s \rangle \Downarrow s_1$ and $\langle c, s \rangle \Downarrow s_2$, then $s_1 = s_2$.
\item \emph{Loop exit and invariant} (\texttt{while\_exit\_false}, \texttt{while\_invariant}): If $I$ is preserved by $c$ whenever $\mathrm{evalB}\,t\,b = \mathrm{true}$, then $\langle \mathrm{while}\ b\ \mathrm{do}\ c, s \rangle \Downarrow s'$ and $I(s)$ imply $I(s') \land \mathrm{evalB}\,s'\,b = \mathrm{false}$.
\item \emph{Bounded loop iterations} (\texttt{bigStep\_while\_iff\_loopIter}, \texttt{loopIter\_det}): Defining $\mathrm{LoopIter}\,b\,c\,k\,s\,s'$ for loops executing exactly $k \in \mathbb{N}$ iterations, $\langle \mathrm{while}\ b\ \mathrm{do}\ c, s \rangle \Downarrow s' \iff \exists k,\; \mathrm{LoopIter}\,b\,c\,k\,s\,s'$, and both $k$ and $s'$ are uniquely determined by~$s$.
\item \emph{Program equivalence} (\texttt{ComEquiv}): Defining $c_1 \equiv c_2$ as $\forall s\,s',\; \langle c_1, s \rangle \Downarrow s' \iff \langle c_2, s \rangle \Downarrow s'$, we prove reflexivity, symmetry, transitivity, unit laws (\texttt{skip\_seq\_equiv}, \texttt{seq\_skip\_equiv}), associativity (\texttt{seq\_assoc\_equiv}), and loop unfolding (\texttt{while\_unfold\_equiv}).
\item \emph{Unmodified variables} (\texttt{bigStep\_preserves\_unmodified}): For the syntactic write set $\mathrm{modifies}\,c\,x$, if $\langle c, s \rangle \Downarrow s'$ and $\neg\,\mathrm{modifies}\,c\,x$, then $s'(x) = s(x)$.
\end{enumerate}
\end{theorem}

All five results are proven constructively; only \texttt{bigStep\_preserves\_unmodified} uses \texttt{propext} (via \texttt{simp}), while \texttt{bigStep\_det}, \texttt{while\_invariant}, \texttt{bigStep\_while\_iff\_loopIter}, and \texttt{while\_unfold\_equiv} use no axioms at all.

\section{Hoare Logic and Soundness}
\label{sec:hoare}

An \emph{assertion} is a predicate $P : \mathrm{State} \to \mathrm{Prop}$. Semantic assignment substitution is defined by $\mathrm{asgnSub}\,x\,a\,Q := \lambda s.\, Q\,(\mathrm{update}\,s\,x\,(\mathrm{evalA}\,s\,a))$.

\begin{definition}[Semantic Validity and Hoare Proof System]
A partial-correctness triple $\{P\}\,c\,\{Q\}$ is \emph{semantically valid} (\texttt{Valid P c Q}) if
\[
\forall s\,s',\; P(s) \land \langle c, s \rangle \Downarrow s' \implies Q(s').
\]
The inductive derivability predicate $\mathrm{Hoare}\,P\,c\,Q$ (written $\vdash \{P\}\,c\,\{Q\}$) comprises the six standard rules:
\begin{enumerate}
\item (\texttt{skip}) $\vdash \{P\}\,\mathrm{skip}\,\{P\}$;
\item (\texttt{assign}) $\vdash \{\mathrm{asgnSub}\,x\,a\,Q\}\,x := a\,\{Q\}$;
\item (\texttt{seq}) from $\vdash \{P\}\,c_1\,\{R\}$ and $\vdash \{R\}\,c_2\,\{Q\}$, derive $\vdash \{P\}\,c_1 ; c_2\,\{Q\}$;
\item (\texttt{ite}) from $\vdash \{P \land b = \mathrm{true}\}\,c_1\,\{Q\}$ and $\vdash \{P \land b = \mathrm{false}\}\,c_2\,\{Q\}$, derive $\vdash \{P\}\,\mathrm{if}\ b\ \mathrm{then}\ c_1\ \mathrm{else}\ c_2\,\{Q\}$;
\item (\texttt{while\_}) from $\vdash \{I \land b = \mathrm{true}\}\,c\,\{I\}$, derive $\vdash \{I\}\,\mathrm{while}\ b\ \mathrm{do}\ c\,\{I \land b = \mathrm{false}\}$;
\item (\texttt{conseq}) from $P \Rightarrow P'$, $\vdash \{P'\}\,c\,\{Q'\}$, and $Q' \Rightarrow Q$, derive $\vdash \{P\}\,c\,\{Q\}$.
\end{enumerate}
\end{definition}

We derive one-sided consequence rules (\texttt{hoare\_conseq\_left}, \texttt{hoare\_conseq\_right}), combined assignment/skip/while rules (\texttt{hoare\_assign\_of\_imp}, \texttt{hoare\_skip\_of\_imp}, \texttt{hoare\_while\_conseq}), and structural rules \texttt{hoare\_true\_post} ($\vdash \{P\}\,c\,\{\top\}$) and \texttt{hoare\_false\_pre} ($\vdash \{\bot\}\,c\,\{Q\}$).

\begin{theorem}[Soundness and Consistency]
\begin{enumerate}
\item (\texttt{hoare\_sound}) For all $P, c, Q$, if $\vdash \{P\}\,c\,\{Q\}$, then $\mathrm{Valid}\,P\,c\,Q$.
\item (\texttt{hoare\_consistent}) The triple $\{\top\}\,\mathrm{skip}\,\{\bot\}$ is not derivable in \texttt{Hoare}.
\end{enumerate}
\end{theorem}
\begin{proof}
Soundness follows by rule induction using individual validity lemmas \texttt{valid\_skip}, \texttt{valid\_assign}, \texttt{valid\_seq}, \texttt{valid\_ite}, \texttt{valid\_while} (via \texttt{while\_invariant}), and \texttt{valid\_conseq}. Consistency follows immediately from soundness instantiated at the constant-$0$ state and the derivation $\langle \mathrm{skip}, s_0 \rangle \Downarrow s_0$. Both proofs depend on no axioms.
\end{proof}

We also verify the semantic rules for conjunction (\texttt{valid\_and}), disjunction (\texttt{valid\_or}), arbitrary-universe quantifiers (\texttt{valid\_exists}, \texttt{valid\_forall}), equivalence transport (\texttt{valid\_equiv\_transport}), and the \emph{constancy/frame rule} (\texttt{valid\_constancy}): if $F$ depends only on variables outside $\mathrm{modifies}\,c$, then $\mathrm{Valid}\,P\,c\,Q$ implies $\mathrm{Valid}\,(P \land F)\,c\,(Q \land F)$.

\section{Weakest Liberal Preconditions}
\label{sec:wlp}

Following Dijkstra \cite{dijkstra1975}, we define the semantic weakest liberal precondition:
\[
\mathrm{wlp}\,c\,Q := \lambda s.\, \forall s',\; \langle c, s \rangle \Downarrow s' \implies Q(s').
\]

\begin{theorem}[Universal, Structural, Fixed-Point, and Conjunctive Properties of \texttt{wlp}]
\begin{enumerate}
\item \emph{Universal property} (\texttt{valid\_iff\_imp\_wlp}, \texttt{valid\_wlp}, \texttt{wlp\_weakest}, \texttt{wlp\_mono}): $\mathrm{Valid}\,P\,c\,Q \iff (P \Rightarrow \mathrm{wlp}\,c\,Q)$, and \texttt{wlp} is monotone in~$Q$.
\item \emph{Structural equations} (\texttt{wlp\_skip}, \texttt{wlp\_assign}, \texttt{wlp\_seq}, \texttt{wlp\_ite}, \texttt{wlp\_while\_unfold}):
\begin{align*}
\mathrm{wlp}\,\mathrm{skip}\,Q &\iff Q, \\
\mathrm{wlp}\,(x := a)\,Q &\iff \mathrm{asgnSub}\,x\,a\,Q, \\
\mathrm{wlp}\,(c_1 ; c_2)\,Q &\iff \mathrm{wlp}\,c_1\,(\mathrm{wlp}\,c_2\,Q), \\
\mathrm{wlp}\,(\mathrm{if}\ b\ \mathrm{then}\ c_1\ \mathrm{else}\ c_2)\,Q &\iff (b = \mathrm{true} \to \mathrm{wlp}\,c_1\,Q) \land (b = \mathrm{false} \to \mathrm{wlp}\,c_2\,Q), \\
\mathrm{wlp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q &\iff (b = \mathrm{false} \to Q) \land (b = \mathrm{true} \to \mathrm{wlp}\,c\,(\mathrm{wlp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q)).
\end{align*}
\item \emph{Greatest fixed point} (\texttt{wlp\_while\_fixed\_point}, \texttt{wlp\_while\_gfp}): Define the monotone transformer $\Phi_{b,c,Q}(X)(s) := (b(s) = \mathrm{false} \to Q(s)) \land (b(s) = \mathrm{true} \to \mathrm{wlp}\,c\,X\,s)$. Then $\mathrm{wlp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q$ is a fixed point of $\Phi_{b,c,Q}$, and for every post-fixed point~$X$ (satisfying $X \Rightarrow \Phi_{b,c,Q}(X)$), we have $X \Rightarrow \mathrm{wlp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q$.
\item \emph{Conjunctivity} (\texttt{wlp\_true}, \texttt{wlp\_and}, \texttt{wlp\_forall}): $\mathrm{wlp}\,c\,\top \iff \top$, $\mathrm{wlp}\,c\,(Q_1 \land Q_2) \iff \mathrm{wlp}\,c\,Q_1 \land \mathrm{wlp}\,c\,Q_2$, and $\mathrm{wlp}\,c\,(\forall a,\, Q_a) \iff \forall a,\, \mathrm{wlp}\,c\,Q_a$.
\item \emph{Bounded approximation} (\texttt{wlpIter\_antitone}, \texttt{wlp\_while\_iff\_forall\_wlpIter}): Defining $\mathrm{wlpIter}\,b\,c\,Q\,0 := (b = \mathrm{false} \to Q)$ and $\mathrm{wlpIter}\,b\,c\,Q\,(k+1) := \Phi_{b,c,Q}(\mathrm{wlpIter}\,b\,c\,Q\,k)$, the sequence is antitone and satisfies
\[
\mathrm{wlp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q\,s \iff \forall k \in \mathbb{N},\; \mathrm{wlpIter}\,b\,c\,Q\,k\,s.
\]
\end{enumerate}
\end{theorem}

\section{Completeness and Cook-Style Relative Completeness}
\label{sec:completeness}

In the unrestricted semantic setting ($\mathrm{Assertion} := \mathrm{State} \to \mathrm{Prop}$), completeness follows by structural induction on commands using $\mathrm{wlp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q$ directly as the loop invariant:

\begin{theorem}[Unrestricted Completeness]
For every command~$c$ and assertions $P, Q$:
\begin{enumerate}
\item (\texttt{hoare\_wlp}) $\vdash \{\mathrm{wlp}\,c\,Q\}\,c\,\{Q\}$.
\item (\texttt{hoare\_complete}, \texttt{hoare\_iff\_valid}) $\vdash \{P\}\,c\,\{Q\} \iff \mathrm{Valid}\,P\,c\,Q$.
\end{enumerate}
\end{theorem}

To capture Cook's (1978) theorem \cite{cook1978} faithfully---where assertions are drawn from a restricted language fragment $L \subseteq \mathrm{Assertion}$ such as first-order Peano arithmetic---we define a restricted proof system \texttt{HoareIn L} whose constructors explicitly require language membership:
\begin{itemize}
\item \texttt{skip} requires $L(P)$;
\item \texttt{assign} proves $\mathrm{HoareIn}\,L\,P\,(x := a)\,Q$ given $L(P)$, $L(Q)$, and $\forall s,\; P(s) \to Q(\mathrm{update}\,s\,x\,(\mathrm{evalA}\,s\,a))$;
\item \texttt{ite} requires $L(P)$ and $L(Q)$;
\item \texttt{while\_} requires $L(I)$ and $L(I \land b = \mathrm{false})$;
\item \texttt{conseq} requires $L(P)$ and $L(Q)$ on the derived endpoints.
\end{itemize}

Define two properties of an assertion fragment $L$:
\begin{align*}
\mathrm{Expressive}\,L &:= \forall c\,Q,\; L(Q) \implies \exists A,\; L(A) \land \forall s,\; (A(s) \iff \mathrm{wlp}\,c\,Q\,s), \\
\mathrm{GuardClosed}\,L &:= \forall P\,b\,v,\; L(P) \implies L(\lambda s.\, P(s) \land \mathrm{evalB}\,s\,b = v).
\end{align*}

\begin{theorem}[Cook's Relative Completeness]
Let $L : \mathrm{Assertion} \to \mathrm{Prop}$ be any assertion fragment.
\begin{enumerate}
\item (\texttt{hoareIn\_mem}) Every derivation $\mathrm{HoareIn}\,L\,P\,c\,Q$ satisfies $L(P) \land L(Q)$.
\item (\texttt{hoareIn\_sound}, \texttt{hoareIn\_to\_hoare}) Every derivation in \texttt{HoareIn L} is semantically valid and maps to a derivation in \texttt{Hoare}.
\item (\texttt{cook\_relative\_completeness}) If $\mathrm{Expressive}\,L$ and $\mathrm{GuardClosed}\,L$, then for all $c$ and all $P, Q$ with $L(P)$ and $L(Q)$,
\[
\mathrm{Valid}\,P\,c\,Q \implies \mathrm{HoareIn}\,L\,P\,c\,Q.
\]
\item (\texttt{cook\_iff\_valid}) Under the same hypotheses, $\mathrm{HoareIn}\,L\,P\,c\,Q \iff \mathrm{Valid}\,P\,c\,Q$ for all $P, Q \in L$.
\item (\texttt{hoare\_complete\_via\_cook}) Instantiating $L := \lambda \_.\, \top$ (\texttt{full\_expressive}, \texttt{full\_guardClosed}) recovers unrestricted completeness as a corollary.
\end{enumerate}
\end{theorem}
\begin{proof}
We proceed by induction on~$c$. For \texttt{skip} and \texttt{assign}, validity directly supplies the needed implication. For $c_1 ; c_2$, expressiveness yields $R \in L$ equivalent to $\mathrm{wlp}\,c_2\,Q$, enabling recursive derivations for $c_1$ and $c_2$. For $\mathrm{if}\ b\ \mathrm{then}\ c_1\ \mathrm{else}\ c_2$, \texttt{GuardClosed L} ensures $P \land b = \mathrm{true}$ and $P \land b = \mathrm{false}$ remain in~$L$. For $\mathrm{while}\ b\ \mathrm{do}\ c$, expressiveness yields a loop invariant $I \in L$ equivalent to $\mathrm{wlp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q$; by \texttt{GuardClosed L}, both $I \land b = \mathrm{true}$ and $I \land b = \mathrm{false}$ lie in~$L$, and \texttt{wlp\_while\_unfold} discharges the premise, invariant preservation, and exit implication. Notably, this entire proof uses no axioms at all.
\end{proof}

\section{Total Correctness and Divergence Separation}
\label{sec:total}

A total-correctness triple $[P]\,c\,[Q]$ is semantically valid (\texttt{ValidTotal P c Q}) if $\forall s,\; P(s) \implies \exists s',\; \langle c, s \rangle \Downarrow s' \land Q(s')$. We define the weakest precondition $\mathrm{wp}\,c\,Q := \lambda s.\, \exists s',\; \langle c, s \rangle \Downarrow s' \land Q(s')$ and prove \texttt{validTotal\_implies\_valid} (via \texttt{bigStep\_det}).

The inductive proof system \texttt{HoareTotal} replaces the partial-correctness \texttt{while\_} rule with a variant rule parameterized by a termination measure $v : \mathrm{State} \to \mathbb{N}$:
\[
\frac{\forall n \in \mathbb{N},\; \vdash_{\mathrm{tot}} [I \land b = \mathrm{true} \land v = n]\,c\,[I \land v < n]}{\vdash_{\mathrm{tot}} [I]\,\mathrm{while}\ b\ \mathrm{do}\ c\,[I \land b = \mathrm{false}]}.
\]

\begin{theorem}[Soundness, Completeness, and Separation for Total Correctness]
\begin{enumerate}
\item (\texttt{hoareTotal\_sound}) If $\vdash_{\mathrm{tot}} [P]\,c\,[Q]$, then $\mathrm{ValidTotal}\,P\,c\,Q$.
\item (\texttt{hoareTotal\_wp}, \texttt{hoareTotal\_complete}, \texttt{hoareTotal\_iff\_validTotal}) $\vdash_{\mathrm{tot}} [P]\,c\,[Q] \iff \mathrm{ValidTotal}\,P\,c\,Q$.
\item (\texttt{diverge\_nonterm}, \texttt{hoare\_diverge\_false}, \texttt{wlp\_diverge}) For $\mathrm{divergeCom} := \mathrm{while}\ \mathrm{true}\ \mathrm{do}\ \mathrm{skip}$, no terminating execution exists; hence $\vdash \{\top\}\,\mathrm{divergeCom}\,\{\bot\}$ is derivable and $\mathrm{wlp}\,\mathrm{divergeCom}\,Q\,s$ holds for all $Q, s$.
\item (\texttt{not\_validTotal\_diverge}, \texttt{not\_hoareTotal\_diverge}) Neither $\mathrm{ValidTotal}\,\top\,\mathrm{divergeCom}\,\top$ nor $\vdash_{\mathrm{tot}} [\top]\,\mathrm{divergeCom}\,[\top]$ holds.
\end{enumerate}
\end{theorem}
\begin{proof}
Soundness of the variant rule follows by strong induction on an upper bound for $v(s)$. For completeness of the \texttt{while\_} rule, we assign to every state $s \in \mathrm{wp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q$ its unique iteration count $k$ given by \texttt{bigStep\_while\_iff\_loopIter} and \texttt{loopIter\_det} (extracted via \texttt{Classical.choose}). Each loop body step strictly decreases $k$ by~$1$ and preserves $\mathrm{wp}\,(\mathrm{while}\ b\ \mathrm{do}\ c)\,Q$.
\end{proof}

\section{Concrete Verified Program Examples}
\label{sec:examples}

To demonstrate usability and non-vacuity of the proof systems, Section~9 of \texttt{HoareWhile.lean} formalizes seven classic programs (with distinctness hypotheses on aliased variable indices):
\begin{enumerate}
\item \emph{Temporary-variable swap} (\texttt{swapTemp\_spec}): $\mathtt{tmp} := x;\; x := y;\; y := \mathtt{tmp}$ satisfies $\{x = a \land y = b\}\,\cdot\,\{x = b \land y = a\}$.
\item \emph{Arithmetic in-place swap} (\texttt{swapArith\_spec}): $x := x + y;\; y := x - y;\; x := x - y$ satisfies $\{x = a \land y = b\}\,\cdot\,\{x = b \land y = a\}$ over unbounded~$\mathbb{N}$ without a temporary variable.
\item \emph{Countdown loop} (\texttt{countdown\_spec}, \texttt{countdown\_total}): $\mathrm{while}\ (1 \le n)\ \mathrm{do}\ n := n - 1$ satisfies both $\{\top\}\,\cdot\,\{n = 0\}$ and $[\top]\,\cdot\,[n = 0]$ (variant $s(n)$).
\item \emph{Gauss summation} (\texttt{sum\_spec}, \texttt{sum\_div\_spec}, \texttt{sum\_total}): $\mathtt{acc} := 0;\; i := n;\; \mathrm{while}\ (1 \le i)\ \mathrm{do}\ (\mathtt{acc} := \mathtt{acc} + i;\; i := i - 1)$ uses invariant $2\cdot\mathtt{acc} + i(i+1) = m(m+1)$ and variant $s(i)$ to prove both $2\cdot\mathtt{acc} = m(m+1)$ and $\mathtt{acc} = m(m+1)/2$.
\item \emph{Multiplication by repeated addition} (\texttt{mul\_spec}, \texttt{mul\_total}): $\mathtt{res} := 0;\; \mathtt{cnt} := b;\; \mathrm{while}\ (1 \le \mathtt{cnt})\ \mathrm{do}\ (\mathtt{res} := \mathtt{res} + a;\; \mathtt{cnt} := \mathtt{cnt} - 1)$ uses invariant $a = x \land \mathtt{res} + x\cdot\mathtt{cnt} = x\cdot y$ and variant $s(\mathtt{cnt})$ to prove $\mathtt{res} = x\cdot y$.
\item \emph{Factorial} (\texttt{fact\_spec}): $\mathtt{res} := 1;\; i := n;\; \mathrm{while}\ (1 \le i)\ \mathrm{do}\ (\mathtt{res} := \mathtt{res} \cdot i;\; i := i - 1)$ uses invariant $\mathtt{res}\cdot\mathrm{fact}(i) = \mathrm{fact}(m)$ to prove $\mathtt{res} = \mathrm{fact}(m)$.
\item \emph{Euclidean division and remainder} (\texttt{divMod\_spec}): $q := 0;\; r := a;\; \mathrm{while}\ (b \le r)\ \mathrm{do}\ (r := r - b;\; q := q + 1)$ uses invariant $b = y \land x = q\cdot y + r$ to prove $x = q\cdot y + r \land r < y$.
\end{enumerate}

Applying \texttt{hoareTotal\_sound} yields concrete big-step execution witnesses: \texttt{mulCom\_exec\_3\_4} witnesses $\exists s',\; \langle \mathrm{mulCom}, (a \mapsto 3, b \mapsto 4) \rangle \Downarrow s' \land s'(\mathtt{res}) = 12$, and \texttt{sumCom\_exec\_5} witnesses $\exists s',\; \langle \mathrm{sumCom}, (n \mapsto 5) \rangle \Downarrow s' \land s'(\mathtt{acc}) = 15$.

\section{Lean 4 Verification and Provenance}

All 8 inductive types, 26 definitions, and 111 theorems in \texttt{HoareWhile.lean} (1{,}601 lines, 65{,}602 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 14 depend on no axioms at all, 7 depend only on \texttt{[propext]}, and 9 depend on \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Arithmetic substitution & \texttt{evalA\_substA} & \texttt{propext} \\
Boolean substitution & \texttt{evalB\_substB} & \texttt{propext} \\
Big-step determinism & \texttt{bigStep\_det} & (none) \\
Loop invariant principle & \texttt{while\_invariant} & (none) \\
Loop-iteration equivalence & \texttt{bigStep\_while\_iff\_loopIter} & (none) \\
While-unfolding equivalence & \texttt{while\_unfold\_equiv} & (none) \\
Unmodified-var preservation & \texttt{bigStep\_preserves\_unmodified} & \texttt{propext} \\
Hoare soundness & \texttt{hoare\_sound} & (none) \\
Hoare consistency & \texttt{hoare\_consistent} & (none) \\
Constancy/frame rule & \texttt{valid\_constancy} & \texttt{propext} \\
\texttt{wlp} greatest fixed point & \texttt{wlp\_while\_gfp} & (none) \\
Bounded \texttt{wlp} approx. & \texttt{wlp\_while\_iff\_forall\_wlpIter} & \texttt{propext} \\
Hoare derivability of \texttt{wlp} & \texttt{hoare\_wlp} & (none) \\
Unrestricted completeness & \texttt{hoare\_complete} & (none) \\
Soundness + completeness & \texttt{hoare\_iff\_valid} & (none) \\
\texttt{HoareIn} membership & \texttt{hoareIn\_mem} & (none) \\
\texttt{HoareIn} soundness & \texttt{hoareIn\_sound} & (none) \\
Cook relative completeness & \texttt{cook\_relative\_completeness} & (none) \\
Total correctness soundness & \texttt{hoareTotal\_sound} & \texttt{propext, Classical.choice, Quot.sound} \\
Total correctness complete & \texttt{hoareTotal\_complete} & \texttt{propext, Classical.choice, Quot.sound} \\
Partial divergence rule & \texttt{hoare\_diverge\_false} & (none) \\
Total divergence separation & \texttt{not\_hoareTotal\_diverge} & \texttt{propext, Classical.choice, Quot.sound} \\
Temp-variable swap & \texttt{swapTemp\_spec} & \texttt{propext} \\
Arithmetic in-place swap & \texttt{swapArith\_spec} & \texttt{propext} \\
Gauss summation (partial) & \texttt{sum\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Gauss summation (total) & \texttt{sum\_total} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplication (total) & \texttt{mul\_total} & \texttt{propext, Classical.choice, Quot.sound} \\
Factorial (partial) & \texttt{fact\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Euclidean div/mod (partial) & \texttt{divMod\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Execution witness ($3 \cdot 4 = 12$) & \texttt{mulCom\_exec\_3\_4} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{HoareWhile.lean} (namespace \texttt{HoareWhile}; verbatim transcript in \texttt{anc/verification.log}). Totals: 14 declarations using no axioms, 7 using \texttt{[propext]}, 9 using \texttt{[propext, Classical.choice, Quot.sound]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}